\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage[margin=1.14in,letterpaper,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Low-degree correspondences on quaternionic congruence curves},
  pdfauthor={Meng Tong}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\F}{\mathbf F}
\newcommand{\HH}{\mathfrak H}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}

\newcommand{\PSL}{\mathrm{PSL}_2(\R)}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\GL}{\mathrm{GL}_2}
\newcommand{\PGL}{\mathrm{PGL}_2}

\newcommand{\trp}{^{\mathrm t}}
\newcommand{\sbar}{\overline{\mathbf F}}

\DeclareMathOperator{\nrd}{nrd}
\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\trd}{trd}
\title[Correspondences on quaternionic congruence curves]{Low-degree correspondences on quaternionic congruence curves}
\author{Meng Tong}
\date{}
\begin{document}
\begin{abstract}
Let $\Gamma$ be a discrete subgroup of $\mathrm{PSL}_2(\mathbf R)$
containing a principal congruence group of an indefinite quaternion algebra
over $\mathbf Q$. If the compactified quotient has genus at least
$29\,493$, every complex automorphism comes from the normalizer of $\Gamma$.
We prove the rational base field case of the Kontogeorgis--Rotger
conjecture, counting exceptional groups up to conjugacy in
$\mathrm{PSL}_2(\mathbf R)$. For geometrically connected classical
modular curves, every complex automorphism is modular in genus at least
$10\,436$. This proves Conjecture~1.1 of Dose, Lido and Mercuri
without a bound on the CM part of the Jacobian.
We also consider effective correspondences
with each component finite and surjective over both curves.
If some component does not come from commensurability, we bound the
degree over the source from below in terms of the area of the target
and a common good prime, independently of the degree over the target. We obtain the
bound from a quadratic Hecke identity by cancelling common subdivisors and
propagating the resulting equality along Hecke orbits.
For a fixed common good prime, irreducible examples with nonzero action
on Jacobians attain the linear order of growth.
\end{abstract}
\maketitle
\section{Introduction}
A compact Riemann surface of genus at least two remembers its unramified
uniformization. If it is obtained by filling in cusps or by forgetting the
orders of elliptic points, an automorphism of the compactification can fail
to preserve those data. Kontogeorgis and Rotger
\cite[Conjecture~1.1]{KR} asked whether only finitely many arithmetic
congruence groups give rise to such exceptional automorphisms. We consider
the case in which the defining quaternion algebra has centre $\Q$.

Fix an indefinite quaternion algebra $B/\Q$ of reduced discriminant $D$,
together with a real splitting. We include $B=M_2(\Q)$, with $D=1$.
For a maximal order $\OO$, let $\OO^1$ be its norm-one group, write $P$ for
projectivization and put
\[
 K_{\OO}(n)=P\{b\in\OO^1 \mid b-1\in n\OO\}\qquad(n\ge1).
\]
A \emph{congruence group} here is any discrete subgroup $\Gamma$ of
$G=\PSL$ containing such a $K_{\OO}(n)$. A nonzero integral two-sided
ideal contains $n\OO$ for some $n$, so this agrees with the convention
of \cite[\S1.1]{KR}. Write $X_\Gamma$ for the smooth compactification
of $\Gamma\backslash\HH$ and put
\[
 I_\Gamma=\frac{3}{\pi}\area(\Gamma\backslash\HH).
\]
We compute this area with the original stabilizers and cusps. It can be
fractional. All curves and maps in the statements below are over $\C$.

\begin{thm}\label{thm:main}
If $g(X_\Gamma)\ge 29\,493$, the natural map
\[
 N_G(\Gamma)/\Gamma \longrightarrow \Aut(X_\Gamma)
\]
is an isomorphism. Only finitely many $G$-conjugacy classes of congruence
groups give exceptions, as $B$ and the level vary.
\end{thm}

For congruence groups the finiteness assertion also follows from the genus
bound by Riemann--Roch and Qiu's finiteness theorem for bounded gonality
\cite[Theorem~2.2.1]{Qiu}. We bound the hyperbolic area of an
exception and control both its discriminant and the index of a subgroup
in a suitable maximal order. The original group may contain elements of
nonsquare reduced norm. Even in the split case we allow discrete overgroups
outside $P\SL(\Z)$.

\subsection{A bound in one direction}
Let $X=X_\Gamma$ and $Y=X_\Lambda$, possibly for different algebras.
Write $I_X=I_\Gamma$ and $I_Y=I_\Lambda$, with the presentations understood.
A correspondence $Z$ on $X\times Y$ will mean a nonzero effective cycle
with integral coefficients, each component finite and surjective over
both curves. Write $d_X(Z)$ for its degree over $X$, counted with
multiplicities. Thus the graph of a map $X\to Y$ of any positive degree
has $d_X=1$.

Call a component \emph{uniformizing} if it is the closure of the image of
\[
 z\longmapsto(\Gamma z,\Lambda a z),\qquad
 a\in G,\quad a\Gamma a^{-1}\ \text{commensurable with }\Lambda .
\]
Such a component requires equal discriminants
(Lemma~\ref{lem:span}). Choose presentations $K_{\OO}(n)\subseteq\Gamma$
and likewise for $\Lambda$. Let $S_X$ consist of the prime divisors of
$Dn$, and define $S_Y$ analogously. For the moment these presentations
are arbitrary. A prime outside the corresponding set is called good.
Set
\[
 K(t)=(t+1)(4t+1),\qquad
 c_Y=\max\left(\left\{\frac{325}{32768}\right\}
       \cup\left\{\frac{p-1}{12(p^2+1)}
          \ \middle|\ p\in\{2,3,5,7\}\setminus S_Y\right\}\right).
\]

\begin{thm}\label{thm:one}
Let $\ell$ be a prime outside $S_X\cup S_Y$. If $Z$ has a component
which is not uniformizing, then
\[
 d_X(Z)\ \ge\ \frac{c_Y I_Y}{K(\ell)}.
\]
The transposed inequality holds with $X,Y$ interchanged.
\end{thm}

There is no restriction on $d_Y(Z)$ or on the field of definition of
$Z$. For example, when $2$ is good for both $X$ and $Y$, the lower
bound is $I_Y/1620$. If in addition $g(Y)\ge137$, every nonconstant
morphism $X\to Y$ comes from a conjugate subgroup inclusion. Indeed,
$I_Y\ge12(g(Y)-1)\ge12\cdot136>1620$, whereas the graph has
degree one over $X$. Section~\ref{sec:linear} gives irreducible
examples attaining the linear order of growth in both directions,
with nonzero action on Jacobians.

\begin{cor}\label{cor:iso}
An isomorphism $X_\Gamma\simeq X_\Lambda$ of curves of genus at least
$96\,642$ is induced by a conjugacy in $G$.
\end{cor}
The two sets of bad primes in this corollary need not coincide.

For geometrically connected classical modular curves the split algebra
and trivial norm squareclass give sharper bounds, as we show in
Section~\ref{sec:bounds}.

\begin{cor}\label{cor:classical}
Let $H$ be a subgroup of $\mathrm{GL}_2(\mathbf Z/n\mathbf Z)$
with $-I\in H$ and surjective determinant. If $g(X_H)\ge10\,436$, every
complex automorphism of $X_H$ is modular in the sense of
\cite[Definition~3.1]{DLM2}.
For two such curves, possibly of
different levels, every complex isomorphism in genus at least
$47\,573$ is induced by an element of $\PGL^+(\Q)$.
\end{cor}

The automorphism assertion proves Conjecture~1.1 of Dose, Lido and
Mercuri \cite{DLM2} with $g_0=10\,436$.

\subsection{How the proof works}
On the principal covers we keep all full-level components.
Arithmetic Frobenius and the scalar diamond permute the correspondences.
A quadratic identity on Jacobian homomorphisms compares effective cycles
built from translates of one correspondence. It requires no commutation
with Hecke operators.

At two source points with a common Hecke neighbour we cancel two blocks
from linearly equivalent divisors. For $q=\ell+1$ and degree $e$ upstairs,
this reduces the comparison bound from $4q^2e$ to $(4q^2-3q)e$, below
the target gonality. Infinite interior Hecke orbits propagate equality.
Summing over a finite orbit of correspondences then gives an equality
of cycles that forces cusp preservation and excludes interior ramification.
This recovers the uniformization of each component.

A target cover multiplies the degree over the source and the target
area by the same factor. The source covering degree drops out.
Choosing an adapted maximal order controls the least common good
prime even when local conditions at distinct primes are correlated.

\subsection{Previous work}
When the quotient already has neither elliptic points nor cusps, the
lifting assertion for automorphisms follows directly from covering theory
\cite[Proposition~1.2]{KR}. For compact Shimura curves over $\Q$,
Rotger \cite[Theorems~2 and~4]{Rotger}, Kontogeorgis and Rotger
\cite[Theorems~1.6 and~1.7]{KR}, and Molina and Rotger
\cite[Theorem~3.1]{MR} gave results and criteria at maximal or
Eichler level. Molina and Rotger's Conjecture~1.1 concerns the precise
group at maximal level in every genus at least two. Theorem~\ref{thm:main}
leaves small genera open. For explicit results at bounded discriminant
times level see \cite[Theorem~1.3]{MPSS}. For a sharper analysis of
isomorphisms and isogenies in the family of squarefree Atkin--Lehner
quotients see \cite[Theorems~1.1 and~1.2]{APS}.

For classical modular curves, Dose, Lido and Mercuri
\cite[Theorems~3.12--3.13]{DLM2} gave a criterion involving the CM
part of the Jacobian and proved modularity at prime level $p>311$.
Corollary~\ref{cor:classical} requires no bound on the CM part
and allows composite levels. See also Najman \cite[Theorem~1.1 and Proposition~4.1]{NajA}.
We use the gonality comparison of Hecke correspondences and the
common neighbour from the proof of \cite[Theorem~3.12]{DLM2}. The quadratic relation
below allows arbitrary homomorphisms between the two Jacobians. In that relation a common
neighbour supplies two subdivisors, and propagation replaces a
uniqueness argument for the common neighbour. We use the good-reduction
method of \cite[\S3]{NajG} for a further estimate, independent of
the spectral bound.

Counting supersingular points to rule out low degrees goes back
at least to Ogg \cite[Theorem~3]{Ogg} for modular curves. For
compact Eichler curves of prime level, compare the point count in
\cite[Remark~3.4]{Cheng}. More generally the count in
\cite[(2.1.2) and proof of Proposition~2.2.1]{AH} for trivial
Atkin--Lehner subgroup already gives the same coefficient as our
good-reduction bound at Eichler level prime to $D$. Indeed for a
geometric map $h$, all $\F_{p^2}$-points contribute to the coincidence
divisor of $h$ and $h\circ f^2$ for Frobenius $f$. We need the
estimate on an individual full-level component, possibly with level
at the division primes. Frobenius can move this component. We use
Buzzard's auxiliary model \cite{Buzzard} to count nodes and a scalar
diamond to return to the component.

The assertion about arbitrary discrete overgroups requires control of the
primes of the original group. Volume and gonality bounds for arithmetic
groups and maximal open compact subgroups are available in
\cite{Borel,Qiu}. A maximal enlargement can lose primes. For instance,
$K_{M_2(\Z)}(p)$ lies in the full modular group whatever the prime $p$.
We keep track of the least principal level in a suitable order.
All statements here concern the rational base field. The case of a
totally real field of higher degree in \cite[Conjecture~1.1]{KR} remains
open in this work.

\section{Primes of a congruence group}\label{sec:area}

\subsection{The algebra and the norm character}

\begin{lem}\label{lem:span}
For congruence groups $\Gamma,\Lambda$ with embedded rational
algebras $B,B'$ and $a\in G$, the groups $a\Gamma a^{-1},\Lambda$
are commensurable if and only if $aBa^{-1}=B'$. In particular the
commensurator of $\Gamma$ is $PB^\times(\Q)^+$, the group of
projective rational quaternions of positive reduced norm.
\end{lem}

\begin{proof}
Choose principal subgroups $K\subseteq\Gamma$ and $K'\subseteq\Lambda$.
Each has finite index by covolume. If $a\Gamma a^{-1}$ and $\Lambda$
are commensurable, then $\Delta=aKa^{-1}\cap K'$ has finite index
in both $aKa^{-1}$ and $K'$. Its full inverse image in $\SL(\R)$
lies in both $aBa^{-1}$ and $B'$. The rational span of this inverse
image is an algebra. It acts irreducibly on $\C^2$ since $\Delta$
is cofinite and hence cannot fix a point of $\PP^1(\C)$. By Burnside's
theorem its complex span is the full matrix algebra. Its rational
dimension is therefore at least four, so it equals each of the two
quaternion algebras.

Conversely, suppose $aBa^{-1}=B'$. The conjugate of the first
order and the second order are full lattices in $B'$. Each contains
an integer multiple of the other. Intersecting the two orders
therefore gives a subgroup of norm-one units containing a principal
subgroup on each side. The two unit groups are commensurable, since
reduction modulo an integer has finite image. So are the original
groups after conjugation.

For $B'=B$ the assertion about the commensurator follows by
Skolem--Noether and the scalar centralizer of $M_2(\R)$, as in the
proof of \cite[Theorem~2]{Rotger}. In particular $\Gamma$ itself is
contained in $PB^\times(\Q)^+$.
\end{proof}

Here is a direct proof of the last step, also used in the formal
companion. Lift $a$ to $A\in\SL(\R)$ and choose a rational basis of
$B$. This is a real basis of $M_2(\R)$. Apply a $\Q$-linear functional
$\R\to\Q$ to the four coordinates of $A$, choosing it to keep one
nonzero coordinate nonzero. The result $b\in B$ satisfies
$b x=(AxA^{-1})b$ for every $x\in B$, since left and right
multiplication by elements of $B$ have rational matrices in this
basis. Hence $A^{-1}b$ is scalar and $b$ has positive determinant.

Write $\Gamma^1$ for the kernel of the reduced norm modulo rational
squares on $\Gamma$. Let $E$ be the set of split finite
primes at which some element of $\Gamma$ has odd valuation of its
reduced norm. Multiplying a representative by a scalar changes this
valuation by an even integer.

\begin{lem}\label{lem:adapt}
There is a maximal order $\OO$ such that
\begin{equation}\label{eq:norm}
 \Gamma^1\subseteq P\OO^1,\qquad
 [\Gamma:\Gamma^1]\le 2^{\omega(D)+|E|},
\end{equation}
where $\omega(D)$ counts the distinct primes dividing $D$. Take $n$
least positive with $K_{\OO}(n)\subseteq\Gamma^1$. Then every $p\in E$
divides $n$. At such a prime the norm-one lifts stabilize a line modulo
$p$.
\end{lem}

\begin{proof}
The closure of $\Gamma$ in $\PGL(\Q_p)$ at a split prime is compact.
Indeed a principal subgroup has relatively compact image and finitely
many translates cover $\Gamma$. In the Bruhat--Tits tree an orbit of
vertices is finite. Its convex hull is a finite tree with centre a
vertex or an unoriented edge. The parity of the determinant valuation
is the change of colour of a vertex. This follows from the elementary
divisors of two lattices, since adjacent vertices have representatives
of index $p$.

For $p\notin E$ choose a fixed vertex, taking an endpoint if the
centre is an edge. For $p\in E$ the centre is an edge. Choose either
endpoint. Both are fixed by $\Gamma^1$. The original vertex is suitable
at almost all primes by Lemma~\ref{lem:span} applied to a finite list
of coset representatives. In particular $E$ is finite. At each split
place take the endomorphism order of a lattice representing the chosen
vertex. At each division place take the unique maximal order.
Intersecting these orders with $B$ gives a maximal order $\OO$ with
the prescribed completions by the local--global correspondence for
lattices. Here the local lattices differ from the original one at only
finitely many places, so the assertion on completions also follows
from the Chinese remainder theorem.

Scale a representative of an element of $\Gamma^1$ to norm one.
The homothety by which it preserves a chosen local lattice has valuation
zero by the determinant. At the division primes a norm-one element is
a unit. Hence it belongs to $\OO^1$. A positive rational squareclass is
determined by the primes where its valuation is odd. Only primes
dividing $D$ and primes in $E$ can occur, proving \eqref{eq:norm}.
An integer multiple of $\OO$ is contained in the original congruence
ideal, so the stated $n$ exists.

At $p\in E$ fixing the other endpoint amounts to stabilizing a line
in the reduction of the chosen lattice. If $p\nmid n$, strong
approximation for the norm-one group away from infinity
\cite[Theorem~28.2.10]{Voight} makes $K_{\OO}(n)$ transitive on the
neighbours at $p$. Indeed at $p$ we may freely prescribe a matrix
in $\SL(\F_p)$ and at the primes of $n$ impose the identity modulo
the corresponding prime powers. This contradicts the fixed line.
\end{proof}

There is a useful way to see the contradiction without matching
bases. Lift the upper and lower elementary matrices with parameter
one to $u,v\in K_{\OO}(n)$, using norm-one representatives. The
quantity $\det(uv-vu)$ is invariant under simultaneous conjugation.
It is $-1$ modulo $p$ in the coordinates of strong approximation.
It is zero modulo $p$ in coordinates in which both reductions are
upper triangular. The argument includes $p=2$. Applying the same
test to the original order shows already that $E$ is supported
on the original level.

For completeness, one can also check maximality directly, as in the
formal proof. Write $\OO_0$ for the original order. Clearing denominators
of the finitely many changes of basis and their inverses gives
$a\OO_0\subseteq\OO\subseteq a^{-1}\OO_0$ for some integer $a>0$.
Suppose an order $T$ contains $\OO$. Choose $b>0$ with
$bT\subseteq\OO_0$. At a division prime $p$ we have
$|b|_p^2|\nrd(x)|_p^k\le1$ for every $x\in T$ and every $k\ge1$.
Thus $x$ belongs to the unique local maximal order.

At a split prime $p$ take the chosen basis. Let $M$ be the supremum
of the $p$-adic absolute values of all entries of elements of $T$.
It is finite since $abT\subseteq\OO$. For $y\in B$ integral in
these coordinates one has $cy\in\OO$ for an integer $c$ prime to $p$.
Indeed one may remove the entire $p$-part from any denominator for
$y$ in $\OO$. For $x\in T$ the entries of $xyx$ are therefore
bounded by $M$, since $x(cy)x\in T$. Such $y$ are dense in
$M_2(\Z_p)$, so take $y$ to be the matrix unit $e_{ji}$. The
$(i,j)$ entry gives $|x_{ij}|_p^2\le M$. Thus $M^2\le M$, proving
integrality also at $p$. This gives $T=\OO$.

\subsection{The cost of several primes}
Let $S_D$ be the primes dividing $D$, let $S_n$ be the primes dividing
$n$ outside $S_D$, and set $S=S_D\cup S_n$. In the rest of this
section use the order and level of Lemma~\ref{lem:adapt}. Write $H$
for the preimage of $\Gamma^1$ in $\OO^1$, containing both signs.
For $p\in S_n$ put
\[
 b_p=\begin{cases}
  p+1 & p\in E,\\
  p & p\notin E,\ p>2,\\
  1 & p=2,\ p\notin E.
 \end{cases}
\]

\begin{lem}\label{lem:cost}
For any subgroup $H$ as above we have
\[
 [\OO^1:H]\ \ge\ \prod_{p\in S_n} b_p .
\]
\end{lem}

\begin{proof}
Modulo $n$, strong approximation gives the full product of the local
images of norm-one units. Write this product as
\[
 R\times L,\qquad L=\prod_{p\in S_n} L_p,\qquad
 L_p=\SL(\Z/p^{a_p}\Z),\qquad p^{a_p}\parallel n .
\]
At a split prime the reduction is onto since elementary matrices
generate over the local ring. The factor $R$ consists of the actual
images at the division primes. No formula for their orders is required.
If $U$ is the image of $H$, let $W=U\cap L$, with the $R$-coordinate
set to the identity. Then
\begin{equation}\label{eq:split}
 [\OO^1:H]=[R:\operatorname{pr}_R U]\,[L:W].
\end{equation}
This follows by counting the fibres of the projection and using
that $H$ contains the reduction kernel.

No $L_p$ on its own is contained in $W$. Otherwise the principal
subgroup of level $n/p^{a_p}$ would be in $\Gamma^1$. To estimate
$[L:W]$, remove the primes $p\ge5$ in decreasing order. At each step
intersect $W$ with the remaining subproduct, and let $V_p$ be the
projection of that intersection to $L_p$. By the same index formula
as in \eqref{eq:split} this step contributes $[L_p:V_p]$.

Suppose $V_p=L_p$. Lift each of the two elementary generators with
off-diagonal entry $1$ to the intersection. Raise the lift to the
product of the orders of the smaller factors. This kills those
coordinates, and leaves a generator of the same cyclic $p$-group at
$p$, since
\[
 |L_q|=q^{3a_q-2}(q-1)(q+1),\qquad q+1<p\quad(q<p,\ p\ge5).
\]
For the order formula, the first column can be any primitive vector,
and each has $q^{a_q}$ completions. A further power thus recovers the
original elementary generator on the $p$-coordinate alone. The two
generators give all elementary matrices by taking powers, and these
generate by row reduction. This contradicts minimality of $n$.

A proper subgroup of $L_p$ has index at least $p$. Each elementary
generator, being of $p$-power order, would act trivially on fewer
than $p$ cosets. At an edge the entire projection fixes a line modulo
$p$, giving index at least $p+1$ by transitivity. Finally, among
$2,3$ project to the $2$-factor first, if present. At an edge it
contributes at least $3$. Its kernel is the intersection with the
pure $3$-factor when present, hence contributes at least $3$ or,
at an edge, $4$. This last order of projection avoids using coprimality
at $3$ with the order of the $2$-factor.
\end{proof}

\subsection{The area and its support}

\begin{prop}\label{prop:area}
For the resulting presentation, write $S_X=S$. Then
\begin{equation}\label{eq:area}
 I_\Gamma\ \ge\
 2^{-\mathbf1_{2\mid D}}\!
 \prod_{\substack{p\mid D\\p>2}}\frac{p-1}{2}
 \prod_{\substack{p\in S_n\\p>2}}\frac{p+1}{2}.
\end{equation}
If $\Gamma=\Gamma^1$, then
\begin{equation}\label{eq:area1}
 I_\Gamma\ \ge\
  \prod_{p\mid D}(p-1)\prod_{\substack{p\in S_n\\p>2}}p .
\end{equation}
For any fixed $M$ there are finitely many such $\Gamma$ with
$I_\Gamma\le M$, up to conjugacy in $G$.
\end{prop}

\begin{proof}
The maximal order area formula \cite[Theorem~39.1.13]{Voight} gives
\begin{equation}\label{eq:exactarea}
 I_\Gamma=\prod_{p\mid D}(p-1)
       \frac{[\OO^1:H]}{[\Gamma:\Gamma^1]} .
\end{equation}
Each prime in $E$ costs a factor at most two in the denominator and
supplies $p+1$ in the numerator by Lemma~\ref{lem:cost}. At $2\in E$
this leaves $3/2\ge1$. At an odd split prime outside $E$ use
$p\ge(p+1)/2$. This proves \eqref{eq:area}, and omitting the denominator
in the norm-one case gives \eqref{eq:area1}.

For completeness, \eqref{eq:area} bounds every prime of $S$, and hence
$D$, $[\Gamma:\Gamma^1]$ and, by \eqref{eq:exactarea}, $[\OO^1:H]$.
For fixed $D$ the algebra is determined, and maximal orders are
conjugate by \cite[Theorem~28.2.11(b)]{Voight} and Skolem--Noether.
Requiring positive real determinant splits a class into at most two.
The lattice $P\OO^1$ is finitely generated, so has only finitely many
subgroups of a bounded index. For each such $\Gamma^1$, its normalizer
in $G$ is discrete. Indeed any sequence in the normalizer tending to
the identity eventually centralizes a fixed finite generating set, and
the centralizer is trivial. The normalizer thus contains $\Gamma^1$ with
finite index by covolume, leaving finitely many choices of $\Gamma$.
One can also use \cite[Theorem~2.2.3]{Qiu} for this last finiteness
assertion.
\end{proof}

\begin{rem}\label{rem:sharp}
The two kinds of local factor in \eqref{eq:area} can occur together.
Take an odd squarefree $N$ prime to $D$ and use the usual squarefree
Atkin--Lehner construction \cite[\S1.1]{KR}. At split primes away
from $N$ keep the vertex of a maximal order. At each $p\mid N$ keep
the unoriented edge to the neighbour represented in local coordinates
by $\Z_p e_1+p\Z_p e_2$. Let $\Gamma$ consist of the positive rational
projective quaternions preserving these conditions. Its norm-square
kernel is the projective norm-one group of the Eichler order, of index
$\prod_{p\mid N}(p+1)$ in $P\OO^1$ by independent reduction. It has
finite index in $\Gamma$ since the norm classes are supported on $DN$.
Thus $\Gamma$ is discrete.

For each prime $p\mid DN$ choose $b\in B^\times$ of reduced norm $p$
by \cite[Theorem~14.7.4]{Voight}. At the division places choose local
elements $b_v$ of this same norm, and at the split places other than $p$
use $\operatorname{diag}(p,1)$. At $p\mid N$ use
$\left(\begin{smallmatrix}0&-1\\p&0\end{smallmatrix}\right)$, which
exchanges the endpoints. The $b^{-1}b_v$ form a norm-one finite adele.
Strong approximation in the norm-one group gives a rational $u$ such
that $bu$ satisfies the chosen open stabilizer conditions, including
integrality at almost all primes. Each $p$ therefore occurs on its
own in the norm image. The least principal level is $N$ since $N$
works and all its primes reverse edges. Hence
\[
 I_\Gamma=\prod_{p\mid D}\frac{p-1}{2}\prod_{p\mid N}\frac{p+1}{2}.
\]
Compare \cite[Lemma~3.2.1 and (3.11)--(3.12)]{Qiu}. For $D=6$ and
$N=1$ the factor $1/2$ in \eqref{eq:area} is necessary.

Even the cost $p$ away from an edge in Lemma~\ref{lem:cost} cannot
always be raised to $p+1$. In $\SL(\F_3)$ the matrices
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$ square
to $-1$ and anticommute. They generate a quaternion group of order
eight and index three. The projective image of its inverse image
in $\SL(\Z)$ has least principal level three by independent reduction.
These examples concern the area estimate only.
\end{rem}

\section{Principal curves and the Hecke correspondence}\label{sec:frames}

Fix $\ell\nmid Dn$. Enlarge $n$ to a multiple $m$ prime to $\ell$
and divisible by an auxiliary prime $r\ge5$ away from $D\ell$.
We shall do this separately on the two sides of a correspondence.
When we also need good reduction at a prime $p\nmid Dn$, we choose $m$
prime to $p$ as well. We write $\cX$ for the curve of \emph{all} frames
at level $m$. Keeping its different geometric components allows us to
use the same Hecke operator on both sides even when the two levels
have different groups of diamonds.

\subsection{The compact case}
Suppose $D>1$. We give the construction since applying a connected-level
congruence relation directly at full level would require extra
hypotheses on the norm image. A false elliptic curve is an abelian surface
$A$ with the prescribed left $\OO$-action as in \cite[\S1]{Buzzard}.
Use the auxiliary level $U=V_1(r)$ of \cite[\S2]{Buzzard}. It is maximal
at the division primes and has full unit norm image. At a division
prime this follows already from the units of the unramified quadratic
extension. The smallness condition holds since $r\ge5$. By
\cite[Theorem~2.1, Lemma~2.2 and Corollary~2.3]{Buzzard}, the resulting
$X_U$ is a smooth proper fine scheme over $\Z_{(\ell)}$.

Over $X_U$ take the scheme of $\OO$-linear isomorphisms
\[
           \phi:(\OO/m\OO)_{\rm const}\longrightarrow A[m]
\]
whose restriction at $r$ belongs to the given auxiliary orbit.
The inclusion on the source of the restricted frame is multiplication
by $m/r$. Both modules are finite \'etale. After an \'etale base
change the isomorphism and orbit conditions just select sheets of a
finite constant scheme, also at level divisible by primes of $D$.
Thus $\cX$ is smooth and proper. The frame determines the auxiliary
structure. In particular the scalar diamond
$\delta:(A,\phi)\mapsto(A,[\ell]\phi)$ is an automorphism of finite
order of $\cX$, though it may change that structure.

\begin{lem}\label{lem:component}
Every complex component of $\cX$ is uniformized by a torsion-free
principal group of level $m$ for a maximal order. One of them is
$K_{\OO}(m)\backslash\HH$.
\end{lem}

\begin{proof}
The rational homology of a false elliptic curve is a rank-one left
$B$-module by dimension. Its integral homology is a full left
$\OO$-lattice $L$ in $B$. Locally $L$ is principal. At a split prime
the matrix units show that its two rows run independently through
the same lattice. At a division prime take an element of least
valuation. In particular the right order $\OO_R(L)$ is maximal,
and $L/mL$ admits frames by the Chinese remainder theorem. A prescribed
basis at $r$ lifts to the $r$-part of the level since units lift modulo
a nilpotent ideal.

A complex structure commuting with the left action is right
multiplication by $J\in M_2(\R)$ with $J^2=-1$. There are two
half-planes of choices. On the upper one the period map on the lattice
is $x\mapsto x(z,1)^{\rm t}$, where $J(z,1)^{\rm t}=i(z,1)^{\rm t}$.
We check that these periods give abelian varieties. At $z=i$ take
$J_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Choose a rational trace-zero $t$ sufficiently close to $J_0$, using
a rational basis of the trace-zero subspace. The alternating form
$E(x,y)=\trd(t x\bar y)$, with quaternionic conjugation denoted by
a bar, becomes integral on $L$ after positive scaling. It is invariant
under $J$ since $J\bar J=1$. For $t=J_0$ we have
$E(x,xJ_0)=\operatorname{tr}(xx^{\rm t})$, so positivity persists for
our approximation. For $J=gJ_0g^{-1}$ with $\det g>0$ use
$E(xg,yg)=(\det g)E(x,y)$. On the other half-plane change the sign
of $E$. The Riemann relations give an abelian variety, and its
$\OO$-action is algebraic. We use this form only for existence.
Transposes below use the canonical polarizations of \cite[\S1]{Buzzard}.

Conversely, continue a marking of integral homology along paths on
a complex component of $\cX$. The action and the marking modulo $m$
are locally constant. The kernel of the map from complexified homology
to the Lie algebra varies holomorphically by the weight-one period
map. It is a two-dimensional left matrix submodule. Its rows therefore
run through a line of linear forms, whose common kernel recovers
$(z,1)^{\rm t}$ holomorphically. The line it spans cannot be real since
the period kernel is complementary to its conjugate.

Changes of marking are right multiplications by $b\in B^\times$ with
$Lb=L$ and $L(b-1)\subset mL$. They act on the parameter by
$z\mapsto b^{-1}z$. Preservation of the half-plane forces positive
norm and hence norm one. The corresponding group is
$K_{\OO_R(L)}(m)$. It acts freely since an elliptic lift would have
integral trace of absolute value below two and congruent to two
modulo $r$. The period map to the quotient is injective, since equal
period classes yield an isomorphism of the framed complex tori,
necessarily algebraic. Its image is open by the open mapping theorem
and closed by compactness. This proves the claim, after a change
of real coordinates for the lower half-plane. Taking upper periods
with $L=\OO$ gives the specified component.
\end{proof}

\subsection{The two graphs at a good prime}
Pull back the isogeny scheme of \cite[Theorem~4.7]{Buzzard} along
$\cX\to X_U$ on the \emph{source}. It parametrizes a framed object
and an isogeny $\psi:A\to A'$ of false degree $\ell$. Transport
$\phi$ to $\psi\phi$ on the target. The first map to $\cX$ is
finite flat of degree $q=\ell+1$ by base change and the generic count
of lines under Morita equivalence. The second has the same property by
\[
 w:(A,\phi,\psi)\longmapsto(A',\psi\phi,\psi\trp),\qquad w^2=\delta ,
\]
since $\psi\trp\psi=[\ell]$. Let $T$ be the pushforward of the
fundamental cycle by the ordered pair of maps. We have
$T\trp=\delta^{-1}T$ and $T\delta=\delta T$, with composition read
from right to left.

Let $f$ be the $\F_\ell$-scheme Frobenius of the special fibre,
extended to $\sbar_\ell$. We claim that, as a cycle,
\begin{equation}\label{eq:graphs}
                    T_{\sbar_\ell}=\Gamma_f+\delta\Gamma_f\trp .
\end{equation}
At auxiliary level the two parametrizations in the proof of
\cite[Theorem~4.7(v), pp.~15--16]{Buzzard} give an isomorphism
from their disjoint union over the ordinary locus. Thus both generic
multiplicities are one. The special fibre is a Cartier divisor in the
flat regular surface and has no embedded points. No further curve lies
over the supersingular locus by finiteness. Finite \'etale base change
retains these multiplicities. With $F$ the relative Frobenius of the
abelian surface and $V$ its Verschiebung, the two parametrizations
after base change have the following endpoints.
\[
\begin{array}{c|cc}
 &\text{source}&\text{target}\\ \hline
 F &(A,\phi)&(A^{(\ell)},F\phi)\\
 V &(A^{(\ell)},F\phi)&(A,[\ell]\phi)
\end{array}
\]
Indeed a source frame $\eta$ in the second row recovers
$\phi=[\ell]^{-1}V\eta$ on $m$-torsion. This inverse works on
families, including over nonreduced bases, by $FV=VF=[\ell]$
on the respective objects. Both parametrizations into the product
are closed immersions. For the second, use the target projection
and undo the diamond. The inseparable degree of the source projection
in the second row therefore contributes no multiplicity in
\eqref{eq:graphs}.

These arguments include $\ell=2$. The level restriction in
\cite[\S2]{Buzzard} is met at $r$. The local decomposition in
\S3 there uses complementary matrix idempotents, which exist also
over $\Z_2$. The issue of a self-adjoint idempotent in the proof of
Proposition~5.1 there does not enter Theorem~4.7 or the argument here.

\subsection{The split case and the common identities}
For $D=1$ use the compactified curve of ordered bases of elliptic
$m$-torsion. Its geometric components are indexed by primitive
$m$th roots of unity via the Weil pairing and have interior
$K_{M_2(\Z)}(m)\backslash\HH$, up to conjugacy. Apply the divisor
identity of \cite[pp.~7--8]{DLM} with transported bases on each
geometric source component. See also the two projections in the proof
of \cite[Theorem~3.7]{CL}. At a general geometric point the two terms
are the fibre divisors of $\Gamma_f$ and $\delta\Gamma_f\trp$,
with lengths counted even for an inseparable projection. Since the
projections are finite, every component dominates its source component.
The general fibre divisors thus determine the cycle with multiplicities,
giving \eqref{eq:graphs} before passing to $\Pic^0$.

On the complex fibre, both projections of the Hecke correspondence
are \'etale over the interior. A branch takes cusps
to cusps in either direction, as is also seen from the action on
the rational boundary of the half-plane. For a compact Shimura curve
the interior will mean the entire curve.

In either case the $\ell$-isogeny cover over the interior of a
complex component is connected. The lines of the local rank-two
module at $\ell$ form its fibre. By strong approximation at $m$ and
$\ell$ the principal group of the right order induces the full
$\SL(\F_\ell)$ action on these lines up to central sign. Thus every
branch on a given component lands in a single component. Both maps
are locally biholomorphic on the interior by local constancy of the
lines and duality.

Choose a lift $\sigma$ of arithmetic Frobenius at $\ell$.
Label the components by smooth proper specialization and let $\rho$
be the permutation induced by $\sigma$. This labelling uses the
finite \'etale scheme of connected components. Over a strict
henselization, a pair of components disjoint from the generic
correspondence stays disjoint in the special fibre, by flatness
and the open and closed decomposition. The first graph in
\eqref{eq:graphs} identifies the target label, and the second sends
$\rho a$ to $\delta a$. Hence
\begin{equation}\label{eq:labels}
               T:a\longmapsto\rho a,\qquad
               \delta:a\longmapsto\rho^2a .
\end{equation}

Let $A$ now denote the action of $\sigma$ on the covariant rational
$\lambda$-adic Tate module of the product of the component Jacobians,
for a prime $\lambda\ne\ell$. We use pullback followed by pushforward
for correspondences. On this module
\begin{equation}\label{eq:ES}
 T=A+B',\qquad B'=\ell\delta A^{-1},\qquad AB'=B'A=\ell\delta .
\end{equation}
Indeed specialization commutes with proper pushforward, so the
closure cycle on the smooth relative product specializes to
\eqref{eq:graphs}. It is a Cartier divisor on this regular product.
Its first Chern class on the two fibres, smooth proper base change,
cup product and trace along the projections identify the induced
operators on $H^1(1)$, which is the rational Tate module by Kummer
theory. On differences of geometric points $f_*$ acts by arithmetic
Frobenius. Since $f_* f^*=[\ell]$, the action of $f^*$ is
$\ell A^{-1}$. The diamond is defined over the base.

In characteristic zero we also have an identity of cycles
\begin{equation}\label{eq:return}
                  T^2=C_2+q\delta .
\end{equation}
Here $C_2$ parametrizes cyclic kernels of order $\ell^2$ in the
rank-two module, after Morita equivalence in the surface case.
Each has a unique intermediate line. Otherwise the composite kills
all $\ell$-torsion and the second step is the dual of the first.
This gives $q$ returns to the scalar translate. The count takes
place before pushforward, so it includes coincident branches.

\begin{lem}\label{lem:orbit}
Every interior point has infinitely many endpoints under positive
iterates of $T$, and also under positive iterates of $T\trp$.
\end{lem}
\begin{proof}
At depth $k$ there are $q\ell^{k-1}$ cyclic kernels by counting
primitive vectors modulo $\ell^k$ up to units. Factoring the quotient
along its unique chain gives a path of degree $\ell^k$ for elliptic
curves and $\ell^{2k}$ for surfaces.

Fix an unframed target. For surfaces choose rational homology
coordinates at both ends. Every $\OO$-linear homomorphism is right
multiplication by a quaternion $b$ with $Jb=bJ'$ for the two complex
structures. If an isogeny exists, this equation cuts out a real
plane since the centralizer of $J$ is $\R[J]$. On that plane the
absolute reduced norm is a positive definite quadratic form, as
seen by fixing one isogeny and using multiplicativity. The lattice
index of an isogeny is a fixed positive multiple of $|\nrd(b)|^2$
by the determinant of right multiplication. Integral maps thus form
a discrete group of rank at most two and the form takes a fixed
multiple of $\ell^k$ on the required maps. For elliptic curves the
same assertion uses the squared absolute value of a complex multiplier.

There are $O(1+\ell^{k/2})$ such maps to the fixed target. In rank
two bound the first coordinate by positive definiteness and solve
a quadratic for the second. Distinct kernels give distinct maps
even after identifying the targets. A finite set of targets would
therefore contradict the cyclic count for large $k$. The assertion
for $T\trp$ follows since $\delta$ commutes with $T$ and has finite order.
\end{proof}

\section{Gonality of a principal target}\label{sec:gonality}

Write $Y_b$ for the principal component covering $Y$ and $I_b$
for its normalized area. We choose the added auxiliary level away
from $\ell$ and every good prime of $Y$ used in the definition of
$c_Y$. Write $\gon$ for geometric gonality of the smooth compact curve.

\begin{prop}\label{prop:gon}
We have $\gon Y_b\ge c_Y I_b$.
\end{prop}

\begin{proof}
We give the spectral and good-reduction estimates separately.

\smallskip\noindent
\emph{The spectral estimate.}
In curvature $-1$ the conformal area argument of
\cite[\S\S1.5--1.8]{Abr} gives
\[
 \lambda_1\,\area(Y_b^\circ)\le8\pi\,\gon Y_b,
\]
where $Y_b^\circ$ is the interior and $\lambda_1$ is the bottom
of the nonconstant spectrum, including the continuous spectrum
starting at $1/4$ in the split case. We use the lower bound
$\lambda_1\ge1/4-(7/64)^2=975/4096$. In the split case this is
the Kim--Sarnak estimate \cite[Appendix~2]{Kim}, also a consequence
of \cite[Definition~1 and Theorem~1]{BB} for $\GL/\Q$.
For the compact case we use the spectral comparison of Chu and Li
\cite[\S3.1 and (5.2)--(5.3)]{ChuLi}, which uses transfer from the
quaternion algebra to $\GL$ over $\Q$
\cite[Ch.~III, \S14, Theorem~14.4]{JL}. The group in Lemma~\ref{lem:component}
has congruence norm-one lift, given by the two-sided ideal
$m\OO_R(L)$ up to the central sign. Its invariant trace field is
$\Q$ since the traces are integral. Characters through the reduced
norm are constant on a connected component, and the transfer for
a positive eigenvalue is cuspidal with the same spherical parameter
at infinity. The lower bound therefore applies in this case too.
Since $\area(Y_b^\circ)=\pi I_b/3$, we obtain
\[
                  \gon Y_b\ge\frac{\lambda_1}{24}I_b
                           \ge\frac{325}{32768}I_b .
\]

\smallskip\noindent
\emph{The special fibre.}
Let $p$ be a prime away from the discriminant and the chosen
principal level of $Y_b$. Use the model of Section~\ref{sec:frames}
at $p$ and write $f,\delta$ for Frobenius and the scalar $p$ there.
Work over the strict henselization of the unramified local base.
The chosen geometric generic component extends to an open and
closed component. Write $C$ for its geometric special fibre. By
\eqref{eq:labels}, $\tau=\delta^{-1} f^2$ preserves $C$ and has
degree $p^2$. We will exhibit at least
\begin{equation}\label{eq:mass}
                       s=\frac{p-1}{12}I_b
\end{equation}
distinct fixed points of $\tau$.

First suppose that the quaternion algebra of the target is division.
Restrict the isogeny scheme to the given component by the source
map. The scheme is proper and flat over the local base. Its geometric
generic fibre is an \'etale cover of degree $p+1$ of a curve of genus
$g=g(C)$, so the Euler characteristic of its structure sheaf is
$(p+1)(1-g)$. In the special fibre the two pieces are $C$ and the
preceding component $C^-$ in the Frobenius permutation. Their
parametrizations in the product are
\[
           x\mapsto(x,f(x)),\qquad y\mapsto(f(y),\delta y).
\]
The two curves in the isogeny scheme are distinct even if the labels
coincide. They have the same genus by field conjugation, and meet
transversally by \cite[Theorem~4.7(v)]{Buzzard} and \'etale base
change. If they meet at $u$ geometric nodes, the normalization
sequence and constancy of Euler characteristic give
\[
              (p+1)(1-g)=2(1-g)-u .
\]
Thus $u=(p-1)(g-1)=s$ by compactness and freeness at principal
level. Each node yields $x=f(y)$ and $f(x)=\delta y$, hence
$f^2(x)=\delta x$. Distinct nodes give distinct $x$ since the source
projection on the first piece is the identity. We require only
this direction, so coincidences of the two images in the product
create no overcount.

For the split case the required gonality estimate is also
\cite[Theorem~1.2]{NajG}. We give a direct argument, including
$p=2,3$. The mass count on a fixed component occurs in
\cite[Lemma~7.2]{NajG}. Use the smooth proper full-level model
away from $m$ \cite[IV.3]{DR}, \cite[\S3]{CL}. At a cusp the frame
on the $m$-gon fixes $\mu_m$ and a chosen lift of a generator of
the component group. It therefore excludes inversion and nontrivial
rotations. The component $C$ is specified by a primitive value
$\zeta$ of the Weil pairing. The normalized area $I_b$ is
$\frac12|\SL(\Z/m\Z)|$ by surjectivity of reduction and the
distinctness of the two signs modulo $m$.

For a geometric supersingular elliptic curve $E$ there are $2 I_b$
bases with pairing $\zeta$. The origin-preserving automorphism
group acts freely on them. If $\beta\ne1$ fixes a basis, then
$\deg(\beta-1)\ge m^2$, whereas the parallelogram identity gives
$\deg(\beta-1)+\deg(\beta+1)=4$. Thus the Deuring--Eichler mass
formula \cite[(42.3.9)]{Voight} gives
\[
 \sum_{[E]}\frac{2 I_b}{|\Aut(E)|}
          =2 I_b\frac{p-1}{24}=s
\]
distinct points on $C$. We divide by the full automorphism group
once, also in the two small characteristics.

Write $F_2:E\to E^{(p^2)}$ for the composite of the two relative
Frobenius maps. Both $\ker F_2$ and $E[p]$ are supported at the
origin and have length $p^2$, the latter by supersingularity.
They agree as schemes because the local ring at the origin is a
discrete valuation ring. Hence an isomorphism
$\alpha:E^{(p^2)}\to E$ satisfies $\alpha F_2=[p]$. Applied to the
frame, this gives $f^2(x)=\delta x$ at each of the $s$ points.

\smallskip\noindent
\emph{From fixed points to gonality.}
For a map $h:C\to\PP^1$ of degree $d>0$, the two maps $h$ and
$h\circ\tau$ have different degrees. The pullback of the diagonal
by this pair has degree $(1+p^2)d$ and contains the fixed points
above. Thus $d\ge s/(1+p^2)$, as in \cite[Lemma~3.1]{NajG}.
This works for geometric maps, without a descent condition on $h$.

Finally a pencil of given degree over $\C$ can be taken over
$\overline{\Q}$ by finite type of the scheme of maps of that degree.
After a finite local extension take the closure of a pole divisor.
The relative curve is smooth, so the total space is regular and
this yields a line bundle of the same fibre degree. Semicontinuity
gives at least two sections in the special fibre. Removing the
base divisor of two independent sections produces a pencil of at
most the original degree. Consequently
$\gon Y_b\ge\gon C\ge(p-1)I_b/(12(p^2+1))$.
\end{proof}

\section{A quadratic identity on two different curves}\label{sec:quadratic}

Write $\cX,\cY$ for the compactified full curves over $\C$, with
principal components $X_a,Y_b$. On a disjoint union we allow the
correspondence to be zero on some pairs of components. Each
irreducible term must be finite and surjective over the two connected
curves to which it projects. Let $Z$ be a correspondence on
$X_a\times Y_b$ of degree $e$ over $X_a$, extended by zero to the
whole product. In this section we assume
\begin{equation}\label{eq:upstairs}
                   K(\ell)e<\gon Y_b .
\end{equation}
We continue to write $q=\ell+1$, so $K(\ell)=q(4q-3)$.

\subsection{Frobenius and the diamond}
Use the same place and lift of arithmetic Frobenius on both sides,
and extend it to $\sigma\in\Aut(\C)$. Put
\[
          sZ={}^{\sigma} Z,\qquad
          tZ=\delta_Y({}^{\sigma^{-1}} Z)\delta_X^{-1} .
\]
Here subscripts $X,Y$ on operators refer to the respective full
curves. These permutations commute since the diamonds are defined
over $\Q$. Each sends the labels $(a,b)$ to $(\rho_X a,\rho_Y b)$
by \eqref{eq:labels}. In particular $stZ=\delta_Y Z\delta_X^{-1}$.
All target components in this orbit have the same gonality,
since they are conjugate under field automorphisms of $\C$. We may
restrict throughout to the $\rho_X$- and $\rho_Y$-orbits of the two
labels, respectively. These unions are preserved by the Hecke
correspondences, the diamonds and $\sigma$.

Let $u$ be the homomorphism between the products of the component
Jacobians induced by $Z$. Write $su,tu$ for the homomorphisms
induced by $sZ,tZ$. On rational Tate modules \eqref{eq:ES} gives
\[
             su=A_Y u A_X^{-1},\qquad
             tu=B'_Y u (B'_X)^{-1}.
\]
The two factors $\ell$ in the second expression cancel.
The following identity holds without requiring $u$ to intertwine
any pair of Hecke operators.
\begin{equation}\label{eq:mixed}
\begin{split}
 T_Y^2u+(st u)T_X^2+\ell(s^2u+t^2u)\delta_X
   &=T_Y(su+tu)T_X+2\ell(st u)\delta_X .
\end{split}
\end{equation}
Indeed, expand with $T=A+B'$ on each side and move each factor on
the target through the homomorphism by the two conjugation formulas.
For $T_Y(su+tu)T_X$ the coefficients of $A_X^2,A_XB'_X,(B'_X)^2$
on the left of these three monomials are
\[
               (s^2+st)u,\quad (s^2+2st+t^2)u,\quad(st+t^2)u .
\]
On adding $2\ell(st u)\delta_X$ the middle coefficient becomes
$(s^2+4st+t^2)u$ since $A_XB'_X=\ell\delta_X$. These are exactly
the three coefficients on expanding the left side of
\eqref{eq:mixed}. Faithfulness of the Tate module on homomorphisms
gives the identity on Jacobians.

Substituting \eqref{eq:return} and $\delta_Y Z=(stZ)\delta_X$
gives two effective correspondences inducing the same homomorphism,
\begin{equation}\label{eq:LR}
\begin{aligned}
 L(Z)&=C_{2,Y} Z+(stZ)C_{2,X}+2(stZ)\delta_X
                            +\ell(s^2 Z+t^2 Z)\delta_X,\\
 R(Z)&=T_Y(sZ+tZ)T_X .
\end{aligned}
\end{equation}
Both go from $X_a$ to $Y_{\rho_Y^2 b}$ with degree $2q^2e$ over
$X_a$. Indeed the degree of $C_2$ is $\ell q$.

\subsection{Comparison of effective divisors}
We first recall the ordinary comparison used in
\cite[Proposition~2.2]{DLM} and \cite[Proposition~4.1(c)]{NajA}.
For a correspondence $L$ write $L(x)$ for its fibre divisor on
the target. On an irreducible component this is the pushforward
of $[x]$ pulled back to the normalization, counted with its cycle
coefficient. It varies algebraically in the symmetric power by
flatness. Evaluation of a composite agrees with successive
evaluation, first at general points and then everywhere by
separatedness. Thus all the divisor comparisons below hold also
at ramified points.

\begin{lem}\label{lem:ordinary}
Let $L,R$ be correspondences between two connected curves with the
same degree $h$ over the source and the same induced homomorphism.
If the target gonality exceeds $2h$, then $L=R$.
\end{lem}
\begin{proof}
Applying the two homomorphisms to $[x-x']$ gives
\begin{equation}\label{eq:lin}
                 L(x)+R(x')\sim R(x)+L(x') .
\end{equation}
The divisors are equal, for distinct linearly equivalent effective
divisors of this degree yield a pencil of degree at most $2h$.
Fix $x$ and take $x'$ outside the finite inverse images of
$\supp L(x)\cup\supp R(x)$ under the two correspondences. This
gives $L(x)=R(x)$. General fibres determine the cycles with
multiplicities since all their components dominate the source.
\end{proof}

For \eqref{eq:LR} this already gives equality if
$4q^2e<\gon Y_b$. We now prove it under \eqref{eq:upstairs}.
The idea of choosing two points with a common Hecke neighbour
and cancelling a contribution is used in the linear comparison
of \cite[proof of Theorem~3.12, p.~13]{DLM2}.
Here the quadratic relation supplies two contributions.

\begin{prop}\label{prop:equality}
Under \eqref{eq:upstairs}, $L(Z)=R(Z)$ as cycles. The same equality
holds for every member of the orbit under $s,t$.
\end{prop}
\begin{proof}
Abbreviate $L=L(Z)$, $R=R(Z)$ and $T=T_X$. Choose interior points
$x,x'\in X_a$ for which $T(x)$ and $T(x')$ contain a common point
$u$. For $v=x,x'$ we have
\[
               R(v)\ge D_R:=T_Y(sZ+tZ)(u), \qquad \deg D_R=2qe .
\]
Choose one sheet of $T(v)$ ending at $u$. Keep every continuation
of that sheet. Each of the other $q-1$ sheets has a dual continuation
to $\delta_X v$. Consequently
\[
 T^2(v)\ge T(u)+(q-1)[\delta_X v],\qquad
 (C_{2,X}+2\delta_X)(v)\ge T(u)+[\delta_X v]
\]
by \eqref{eq:return}. This counts sheets even if several have
the same image. It follows that
\[
                 L(v)\ge D_L:=(stZ)(T(u)),\qquad \deg D_L=qe .
\]
Indeed $u$ has label $\rho_X a$ and its successors have label
$\rho_X^2 a$. Each side of \eqref{eq:lin} thus contains
$D_L+D_R$. Overlap of their supports is harmless since they
come from different summands on each side. Removing this sum
leaves linearly equivalent effective divisors of degree
\[
                     4q^2e-3qe=K(\ell)e .
\]
They are equal by \eqref{eq:upstairs}. Hence $L(v)-R(v)$ has the
same value at $x$ and $x'$.

The common-neighbour relation on the interior is the support of
$U=T\trp T=\delta_X^{-1}T^2$. It preserves $X_a$. The set reachable
from any interior point by iterations of $U$ is infinite. Otherwise
$T^{2k}=\delta_X^k U^k$ and the finite order of the diamond would
confine all even iterates to a finite set. Its image by $T$ would
do the same for all odd iterates, contradicting Lemma~\ref{lem:orbit}.
If $L(x)-R(x)\ne0$, a point of its support would therefore have
infinitely many inverse images under $L$ or $R$. This proves equality
on the interior and hence equality of cycles. The same proof works
with the corresponding labels for each translate.
\end{proof}

\begin{cor}\label{cor:cycle}
There is an effective cycle $W$ containing $Z$ such that
\begin{equation}\label{eq:cycle}
                    T_Y^2 W+W T_X^2=2T_Y W T_X .
\end{equation}
\end{cor}
\begin{proof}
The homomorphism $u$ is defined over a number field by rigidity of
homomorphisms of abelian varieties. Indeed spread it out over a
connected base over $\overline{\Q}$ and subtract its value at a
closed point. The rigidity lemma gives zero. Choose $r>0$ with
$\sigma^r u=u$ and a common multiple $k>0$ of the two diamond orders.
For $i,j\in\Z$ the homomorphism of $s^i t^j Z$ is
\[
              \delta_Y^j ({}^{\sigma^{i-j}}u)\delta_X^{-j}.
\]
It depends only on $j\bmod k$ and $i-j\bmod r$. Thus we have at
most $kr$ homomorphisms and only finitely many pairs of labels.
For fixed such data Lemma~\ref{lem:ordinary}
gives uniqueness since $2e<K(\ell)e<\gon Y_b$. Thus the orbit is
finite even though we did not assume any field of definition for $Z$.

Take $W$ to be the sum of the distinct members. Then $sW=tW=W$
and $\delta_YW=W\delta_X$. Sum the cycle equalities of
Proposition~\ref{prop:equality} and restore the return terms by
\eqref{eq:return}. This yields \eqref{eq:cycle}. The gonality
comparison took place before summation and imposes no bound on the
size of the orbit.
\end{proof}

\section{From equality of cycles to uniformization}\label{sec:rigidity}

\subsection{Cusps and branch points}
For a correspondence $T$ and a set $S$, write $T(S)$ for the union
of the supports of the fibres at points of $S$. By
Lemma~\ref{lem:orbit}, a finite set of interior points satisfying
$T^2(S)\subseteq T(S)$ must be empty, for otherwise all positive
iterates of one point would lie in $T(S)$. This also applies to
$T\trp$.

\begin{lem}\label{lem:rigidity}
Let $W$ be an effective correspondence on the full curves satisfying
\eqref{eq:cycle}, with each component finite over both factors.
Every component is uniformizing.
\end{lem}
\begin{proof}
Take $S$ to be the set of interior points of $\cY$ over cusps of
$\cX$ in $W$. In \eqref{eq:cycle} the first term on the left
contributes all of $T_Y^2(S)$ above those cusps. The interior part
on the right lies in $T_Y(S)$ since $T_X$ takes cusps to cusps.
This inclusion of supports is valid at special points too. All cycles
are effective and the projections on each component are finite.
Thus $S$ is empty. Transpose \eqref{eq:cycle} to get the converse,
using $T_X\trp,T_Y\trp$. The points removed over the two boundaries
therefore agree on the normalization of each component.

Now let $S$ consist of the interior $\cY$-coordinates of branches
of $W$ ramified over $\cX$ on normalization. This is a finite set.
Each such branch contributes a branch with the same source
ramification to $T_Y^2 W$ at every one of the corresponding endpoints
in $T_Y^2(S)$. Indeed both projections on a local Hecke sheet are
biholomorphic on the interior. By \eqref{eq:cycle} the same reduced
irreducible germ must occur on the right, since finitely many distinct
germs meeting it in dimension zero cannot cover it. There it comes
from a branch of $W$ by biholomorphic changes of both coordinates.
A biholomorphism of reduced germs lifts to an isomorphism of
their normalizations. The projection on a normalized branch thus
changes by local coordinates on both domain and range. That branch
was therefore already ramified over the source. We obtain
$T_Y^2(S)\subseteq T_Y(S)$, and again $S$ is empty. The argument
applies separately to branches at a crossing. Repeated images simply
add multiplicities. Transposition excludes ramification over $\cY$.

Delete the common boundary from the normalization of a component.
It gives finite unramified coverings of both interiors. Identifying
their universal covers gives an element of $G$ conjugating two
finite-index subgroups. This is the asserted uniformization.
\end{proof}

\subsection{Passing to the original curves}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Suppose $K(\ell)d_X(Z)<c_Y I_Y$. Choose full levels as in
Sections~\ref{sec:frames} and~\ref{sec:gonality}, and principal
components with finite maps $X_a\to X$ and $Y_b\to Y$ of degrees
$h_X,h_Y$. These maps may be ramified. Pull the whole cycle back
to $X_a\times Y_b$ with its flat multiplicities. Every upstairs
component dominates a downstairs component, and every downstairs
component is covered. The pullback has degree
\[
                          e=d_X(Z)h_Y
\]
over $X_a$, by counting over a general point of $X_a$. Also
$I_b=h_Y I_Y$ by index, with the stabilizers in the original
area retained. Hence
\[
                 K(\ell)e<c_Y I_b\le\gon Y_b
\]
by Proposition~\ref{prop:gon}. Corollary~\ref{cor:cycle} and
Lemma~\ref{lem:rigidity} apply. Projecting back preserves
commensurability since we pass to finite-index overgroups. This
proves the first assertion. Apply it to $Z\trp$ for the second.
\end{proof}

\begin{cor}\label{cor:map}
Let $\ell$ be a prime outside $S_X\cup S_Y$.
If $c_Y I_Y>K(\ell)$ then every nonconstant morphism $X\to Y$
is induced by an inclusion $a\Gamma a^{-1}\subseteq\Lambda$ with
$a\in G$. Its degree is the index of the inclusion.
\end{cor}
\begin{proof}
The graph has degree one over $X$, so it is uniformizing. For
$\gamma\in\Gamma$ the two points $a\gamma z$ and $az$ agree
modulo $\Lambda$ for each $z\in\HH$. If no element of $\Lambda$
identifies the two transformations, the possible $z$ lie in a
countable union of finite fixed point sets. This proves the inclusion.
To compute the degree, choose a regular value in the target
interior away from elliptic points and the images of the source
cusps. Its lift has trivial stabilizer in $\Lambda$. The fibre is
then in bijection with the cosets of $a\Gamma a^{-1}$ in $\Lambda$.
In particular the map identifies the embedded rational algebras
by Lemma~\ref{lem:span}.
\end{proof}

In particular a uniformizing isomorphism gives a conjugacy.
Conversely, an element of the normalizer acts on the interior and
takes each parabolic stabilizer to a parabolic stabilizer. In
coordinates taking the two cusps to infinity and normalizing their
widths to one, it acts by $z\mapsto z+b$ with $b\in\R$. Thus it
extends across the cusps by multiplication by $e^{2\pi i b}$ in
the local parameters. The same fixed point argument shows that the
kernel of the normalizer action is exactly $\Gamma$.

\section{Numerical consequences and finiteness}\label{sec:bounds}

\subsection{A fixed prime}
If $\ell$ is good on both sides, a nonuniformizing component implies
\[
 I_Y\le B(\ell)d_X(Z),\qquad I_X\le B(\ell)d_Y(Z),\qquad
 B(t)=\frac{32768}{325}K(t) .
\]
In the first inequality we may replace $B(\ell)$ by
$12(p^2+1)K(\ell)/(p-1)$ for any $p\in\{2,3,5,7\}$ good on the
target. For instance if $2$ is good there, then
$d_X(Z)\ge I_Y/(60K(\ell))$, even if $2$ is bad on the source.

Gauss--Bonnet gives $I_Y\ge12(g(Y)-1)+\epsilon$, where we can take
$\epsilon=6$ for split targets because of the presence of a cusp,
and $\epsilon=0$ in general. For $d_X=1$ and $p=\ell$ the resulting
tests are as follows. The last two columns give sufficient target
genera for the conclusion of Corollary~\ref{cor:map}.
\[
\begin{array}{c@{\qquad}r@{\qquad}r@{\qquad}r}
\toprule
 p & 12(p^2+1)K(p)/(p-1) & \text{General} & \text{Split}\\ \midrule
 2 & 1\,620 & 137 & 136\\
 3 & 3\,120 & 262 & 261\\
 5 & 9\,828 & 821 & 820\\
 7 & 23\,200 & 1\,935 & 1\,934\\
\bottomrule
\end{array}
\]
At $\ell=2$ the spectral bound alone gives $B(2)=884736/325$ and
sufficient genus $228$ in both columns.

\subsection{Uniform bounds}
Choose the presentations given by Lemma~\ref{lem:adapt} with the
least levels in their respective orders. Let $\ell$ be the first
\emph{odd} prime outside $S_X\cup S_Y$. Use one of the following
four pairs $(a,w(p))$ for odd primes $p$.
\[
 \begin{array}{lcc}
 \toprule &a&w(p)\\ \midrule
 \text{General}&1/2&(p-1)/2\\
 \text{Split}&1&(p+1)/2\\
 \text{Trivial norm squareclass}&1&p-1\\
 \text{Classical}&1&p\\
 \bottomrule
 \end{array}
 \qquad P(t)=\prod_{\substack{3\le p<t\\p\ \mathrm{prime}}} w(p).
\]
In the first row we keep $1/2$ even if $2\nmid D$. In the third
we use $\Gamma=\Gamma^1$ in Proposition~\ref{prop:area}. The classical
row requires both $D=1$ and $\Gamma=\Gamma^1$. There are then no
ramified primes, so every odd prime in the support contributes at
least $p$ by \eqref{eq:area1}.

\begin{thm}\label{thm:tables}
Suppose $S_X\subseteq S_Y$. Choose the row according to the
target alone. If its genus reaches the one-support threshold, every
nonconstant map $X\to Y$ comes from a conjugate inclusion.
For isomorphisms no containment is needed. If both groups belong
to the indicated class and the common genus reaches the two-support
threshold, every isomorphism comes from conjugacy.
\[
\begin{array}{lcc@{\qquad}cc}
 \toprule
 &\multicolumn{2}{c}{\text{One support}}&
   \multicolumn{2}{c}{\text{Two supports}}\\
 & (p_0,p_1)&\text{Genus}&(p_0,p_1)&\text{Genus}\\ \midrule
 \text{General}&(29,31)&29\,493&(53,59)&96\,642\\
 \text{Split}&(23,29)&18\,754&(43,47)&63\,957\\
 \text{Trivial norm squareclass}&(19,23)&12\,941&(37,41)&47\,574\\
 \text{Classical}&(17,19)&10\,436&(37,41)&47\,573\\
 \bottomrule
\end{array}
\]
\end{thm}

\begin{proof}
If a map fails the conclusion then $I_Y\le B(\ell)$. With support
containment every odd prime below $\ell$ occurs on the target.
Proposition~\ref{prop:area} gives $I_Y\ge aP(\ell)$. For an
isomorphism failing the conclusion use both directions to obtain
$a^2P(\ell)\le I_X I_Y\le B(\ell)^2$. Every prime in the product
occurs at least once and all weights are at least one.

Thus with $j=1$ or $2$ respectively the necessary condition is
\[
                   325^j P(\ell)\le(32768K(\ell)/a)^j .
\]
In each pair of consecutive primes in the table, $p_0$ satisfies
this condition and $p_1$ fails it. For reproducibility the values
of $P(p_0),P(p_1)$ in the four rows are
\[
\begin{array}{rr@{\qquad}rr}
\toprule
\multicolumn{2}{c}{j=1}&\multicolumn{2}{c}{j=2}\\ \midrule
142560 & 1995840 & 5205549888000 & 135344297088000\\
90720  & 1088640 & 104248166400 & 2293459660800\\
92160  & 1658880 & 30656102400 & 1103619686400\\
15015  & 255255 & 100280245065 & 3710369067405\\
\bottomrule
\end{array}
\]
For consecutive primes $p,p'$ we have $K(p')<K(2p)<4K(p)$ by
Bertrand's postulate. Since $w(p)\ge4^j$ for $p\ge p_1$, strict
failure persists. Hence $\ell\le p_0$ and $I_Y\le B(p_0)$.
The first genus for which $12(g-1)+\epsilon>B(p_0)$ is
\[
                      2+\left\lfloor\frac{B(p_0)-\epsilon}{12}\right\rfloor .
\]
Here $\epsilon=6$ in the split and classical rows and $0$ otherwise. This gives the
stated thresholds, with no claim of sharpness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:iso}]
Use the general row of Theorem~\ref{thm:tables}, with identical
presentations for a self-map. The normalizer action is faithful
modulo $\Gamma$ by Section~\ref{sec:rigidity}. Every exceptional
group satisfies $I_\Gamma\le B(29)=1769472/5$. Apply the finiteness
assertion of Proposition~\ref{prop:area}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:classical}]
We follow the convention $-I\in H$ of \cite{DLM2}.
In genus at least two the automorphism scheme is finite, so
base change from $\overline{\Q}$ to $\C$ preserves the geometric
automorphism group.
By \cite[p.~3]{DLM2}, $X_H(\C)$ is the compactified quotient
by the projective image of $\{\gamma\in\SL(\Z):\gamma\bmod n\in H\}$.
This group contains the projective principal subgroup of level $n$
and has trivial norm squareclass. Use the classical row of
Theorem~\ref{thm:tables} with the same presentation twice for
automorphisms, and with the two separate presentations for
isomorphisms. Since both rational algebras are $M_2(\Q)$ in the
standard embedding, Lemma~\ref{lem:span} makes each conjugating
element projectively rational.
\end{proof}

\subsection{Varying the degrees}
More generally a correspondence with a nonuniformizing component
and $d_X,d_Y\le d$ satisfies
\[
                     \max(I_X,I_Y)\ll d\log^2(2d).
\]
Indeed $P(\ell)/4\le I_X I_Y\le d^2 B(\ell)^2$ in the general row.
The prime number theorem gives $\log P(x)=x+o(x)$, whence
$\ell\ll\log(2d)$. This proves finiteness of pairs of conjugacy
classes for each fixed $d$. With only $d_X\le d$ the same argument
from $P(\ell)/4\le I_X d B(\ell)$ gives
\[
                          I_Y\ll d\log^2(2+d I_X).
\]

Both estimates admit elementary constants. We record one choice to
make the dependence on the degrees explicit.

\begin{prop}\label{prop:varying}
Suppose a correspondence has a nonuniformizing component and
$d_X\le d$. Then
\[
                    I_Y\le 2^{40}d\log^2(2+d I_X).
\]
If also $d_Y\le d$, then
$\max(I_X,I_Y)\le 2^{40}d\log^2(2d)$.
\end{prop}

\begin{proof}
Use the general row and the same $\ell$ as above. Since
$B(\ell)\le 2^{10}\ell^2$, we have $I_Y\le 2^{10}d\ell^2$.
Put $t=1+d I_X/2$ for the first assertion and $t=d$ for the second.
In either case $t\ge1$ and
\[
                    P(\ell)\le 4I_X I_Y\le(2^{11}t\ell^2)^2 .
\]
In the first case use $d I_X\le t^2$. In the second use the
transposed bound for $I_X$.

Write $n=\ell-1$ and $\theta(n)=\sum_{p\le n}\log p$. Since
$p\le w(p)^3$ for $p\ge5$, we have
$\theta(n)\le\log 6+3\log P(\ell)$. On the other hand,
\[
 \theta(n)\ge n\log 2-\log(n+1)-2\sqrt n\log n\ge n/8-452.
\]
For the first inequality, the central binomial coefficient satisfies
\[
 n\log 2-\log(n+1)\le \log\binom{n}{\lfloor n/2\rfloor}
 \le \theta(n)+\pi(\sqrt n)\log n .
\]
The lower bound follows by averaging the binomial coefficients.
In the factorial formula each prime power up to $n$ contributes at
most one to the valuation at its prime. Only primes up to $\sqrt n$
can contribute more than once, and the total contribution of each
such prime to the logarithm is at most $\log n$. The second inequality follows from
$1/2\le\log 2\le1$, $\log x\le\sqrt x/16+10$ for $x>0$ and
$(\sqrt n/2-21)^2\ge0$. The logarithmic bound follows on applying
$\log u\le u-1$ to $u=\sqrt x/32$.

Thus $\ell\le3660+24\log P(\ell)$. Taking logarithms in the upper
bound for $P(\ell)$ gives
\[
 \ell\le3660+528\log 2+48\log t+96\log\ell
     \le 5184+48\log t+\ell/4 ,
\]
where we used the logarithmic bound again and $(\sqrt\ell-12)^2\ge0$.
In particular $\ell\le2^{15}\log(2t)$. Substitution gives both claims.
\end{proof}

\subsection{Sharpness for irreducible correspondences}\label{sec:linear}
The linear dependence on area in Theorem~\ref{thm:one} is best
possible for a fixed common good prime. We compare two constructions
on the same curves. In one the action on Jacobians is zero. In the
other its image contains an abelian surface.

\smallskip
\noindent\emph{Zero action.}
In fact, for any fixed pair $X,Y$ in our setting, there is a
nonuniformizing irreducible correspondence with zero action and
degrees $\gon Y,\gon X$. Take minimal pencils
$u:X\to\PP^1$ and $v:Y\to\PP^1$ and impose $u(x)=A(v(y))$
for $A\in\PGL(\C)$, following \cite[Examples~1.2--1.3]{LM}.
Disjointness of the branch sets of $u$ and $Av$ is a nonempty
Zariski open condition on $A$. The fibre product is then smooth,
since at each pair at least one map is unramified. Over the complement
of the branch values, loops around the first set generate transitive
monodromy on the first fibre and act trivially on the second.
The reverse holds for the other set. Hence the product is connected
and irreducible. Its action factors through $J_{\PP^1}=0$.
Distinct $A$ give distinct supports by surjectivity of both pencils.
By Lemma~\ref{lem:span} there are at most countably many
uniformizing supports, since the possible conjugating elements,
if any, form a coset of a countable group. Thus we can also avoid
all of them. For the towers below, the discriminants already differ.

Conversely, for any correspondence acting by zero, its fibres over
$X$ give linearly equivalent divisors on $Y$. They cannot all coincide
since the other projection is finite and surjective. Removing the
common part of two distinct members gives $d_X\ge\gon Y$.
The transpose acts by the dual homomorphism under the principal
polarizations, so $d_Y\ge\gon X$ as well. Compare
\cite[Example~1.7]{LM}. The degrees attained above satisfy
$\gon Y\le g(Y)+1\le 2+I_Y/12$ and the analogous bound for $X$.

\smallskip
\noindent\emph{A common genus-two quotient.}
Write $X_0(D,N)$ for the curve of discriminant $D$ and Eichler
level $N$. Put $U=X_0(1,91)$ and $V=X_0(91,1)$. Fix the isomorphism
over $\Q$ of genus-two quotients
\[
 C=U/\langle w_{91}\rangle\simeq V/\langle w_{91}\rangle .
\]
P\u{a}durariu and Schembri \cite[Remark~4]{PS} credit Jennifer
Balakrishnan with this observation. The isomorphism over $\Q$ is
the level $91$ pair in the genus-two list of
\cite[Theorem~1.2, pp.~2--3]{APS}. Its compatibility with real
structures will be important below.
We use the canonical model of $V$ for a fixed maximal order.
Take $X$ of split principal level $91n$ and $Y$ of principal
level $m$ in discriminant $91$, with $m,n>1$ prime to $2\cdot91$.
For example, take $m=3^i$ and $n=3^j$ with $i,j>0$. As both
exponents tend to infinity, both areas tend to infinity, and
$2$ is good on both sides.
The maps $f:X\to U\to C$ and $h:Y\to V\to C$ have degrees
\[
 \deg f=I_X/56,\qquad \deg h=I_Y/36 .
\]
Indeed the index of $\Gamma_0(91)$ in the modular group is
$8\cdot14$, the maximal order area in our units is $6\cdot12$
by \eqref{eq:exactarea}, and both involution quotients have degree two.

Let $Z$ be any reduced irreducible component of $X\times_C Y$.
Both projections of the product are finite flat by base change,
so every component dominates both curves. No component is
uniformizing by Lemma~\ref{lem:span}. Theorem~\ref{thm:one}
and the degrees of the full product give
\[
 \frac{I_Y}{1620}\le d_X(Z)\le\frac{I_Y}{36},
 \qquad
 \frac{I_X}{1620}\le d_Y(Z)\le\frac{I_X}{56}.
\]
Write $a,b$ for the projections of the normalization of $Z$
to $X,Y$, respectively. Since $fa=hb$, on Jacobians we have
\[
 (b_*a^*)f^*=b_*b^*h^*=[d_Y(Z)]h^*.
\]
As $h_*h^*=[\deg h]$, the image of $b_*a^*$ contains the abelian
surface $h^*J_C$. The same identity of maps gives
\[
 \lambda_Z=\frac{d_X(Z)}{\deg h}=\frac{d_Y(Z)}{\deg f}
 \ge\frac{56}{1620}=\frac{14}{405}.
\]
The shares $\lambda_Z$ sum to one with multiplicity. Thus the
degree bound alone leaves at most $28$ components.

\smallskip
\noindent\emph{Irreducibility at every depth.}
In fact the product has just one component, so both upper bounds
are equalities. We prove this independently of Theorem~\ref{thm:one}.

Both $U$ and $V$ have genus seven. In the genus formula $U$ has
four cusps and elliptic counts $0,4$ of orders two and three.
The compact curve $V$ has no elliptic points, since $13$ splits
in $\Q(i)$ and $7$ splits in $\Q(\sqrt{-3})$.
See \cite[\S3.1]{AH}. The two double covers of $C$ therefore have
eight branch values each. On $U$ the point represented by
$i/\sqrt{91}$ is real and fixed by $w_{91}$, since conjugation is
$z\mapsto-\bar z$. Its image cannot be a branch value of $V\to C$.
The unique point above a real branch value would be real, whereas
$V(\R)$ is empty by \cite[Theorem~0, p.~136]{Shimura} with $F=\Q$,
$n=1$ (in Shimura's notation) and a maximal order. See also
\cite[p.~3]{PS} and \cite[p.~27]{APS}. Since the branch sets
have equal size, some branch value of $V$ is outside the branch
set of $U$.

Here is a proof of $V(\R)=\varnothing$ independent of
\cite[Theorem~0]{Shimura}. By the coarse
moduli description \cite[\S2.1]{APS}, a real point would give a
complex abelian surface with a specified maximal order action,
isomorphic to its conjugate with the conjugate action. Composing
such an isomorphism with complex conjugation gives an
antiholomorphic group automorphism commuting with the order.
We only use invariance of the isomorphism class. As in the proof
of Lemma~\ref{lem:component}, this automorphism acts on rational
homology by right multiplication by $b\in B^\times$, where $B$
is the division algebra of discriminant $91$. Its determinant on
homology is $\nrd(b)^2=1$ since it preserves the integral lattice.
In $B\otimes\R\simeq M_2(\R)$ we have $bJ=-Jb$, where $J$ gives
the complex structure. In a basis with
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
\[
  b=\begin{pmatrix}u&v\\v&-u\end{pmatrix},\qquad
  \nrd(b)=-u^2-v^2<0 .
\]
Thus $\nrd(b)=-1$ and $\trd(b)=0$. The identity $b^2=1$
holds in $B$ since $B\hookrightarrow M_2(\R)$ is injective. In a division
algebra this forces $b=\pm1$, whose images cannot anticommute with $J\ne0$ in $M_2(\R)$.

Work in an algebraic closure of $\C(C)$ and identify curves with
their function fields in composita and intersections.
The cover $Y\to V$ is unramified and Galois with group
$\SL(\Z/m\Z)/\{\pm1\}$ by strong approximation. The normalizer
representing $w_{91}$ preserves the principal group, so $Y\to C$
is Galois. Its only quadratic subfield over $C$ is $V$, since
$\SL(\Z/m\Z)$ is generated by elementary matrices of odd order.
Indeed, over each local factor an invertible first column has
a unit entry, so elementary operations reduce a determinant-one
matrix to the identity. The Chinese remainder theorem realizes
each operation on just one factor. The different branch sets give
$U\ne V$, so $U\cap Y=C$. It follows that $UY/U$ has the same
Galois group as $Y/C$, with unique quadratic subfield $UV$.
The map $U\to C$ is unramified above the branch value just
found, so the quadratic ramification survives in $UV/U$.

On the split side $X/U$ is Galois with group
\[
 H=\bigl(B_7\times B_{13}\times\SL(\Z/n\Z)\bigr)/\{\pm1\},
\]
where $B_p$ denotes the upper triangular subgroup of $\SL(\F_p)$
and the sign is simultaneous. All ramification indices are odd.
Indeed the cusp widths upstairs equal $91n$, and the only
nontrivial interior stabilizers downstairs have order three.
On the other side all indices of $UY/U$ divide two. Hence the
common Galois subextension $X\cap UY$ over $U$ is unramified.

Every unramified quotient of $H$ is an abelian $2$-group.
To see this, kill inertia at infinity. The upper translation by
one generates all upper translations modulo $91n$ by the Chinese
remainder theorem. Their normal closure kills the entire last
factor, since the opposite translations are conjugate to them
and the two kinds generate $\SL(\Z/n\Z)$. What remains is a
quotient of $\F_7^\times\times\F_{13}^\times$. For each independent
choice of roots of $a^2+a+1=0$ modulo $7$ and $13$, the matrix
\[
 \begin{pmatrix} a & -(a^2+a+1)/91\\ 91 & -1-a\end{pmatrix}
 \in\Gamma_0(91)
\]
has order three and fixes a point of $\HH$. Thus its image also
dies in the unramified quotient. Varying one root at a time kills
the order-three subgroup in each factor, as required.

Put $L=X\cap UY$. If $L\ne U$, then $\operatorname{Gal}(L/U)$
is a nontrivial abelian $2$-group. Hence $L$ contains an
unramified quadratic extension of $U$, whereas the only quadratic
extension of $U$ in $UY$ is ramified. Thus $L=U$. Since $UY/U$
is Galois, $[XY:X]=[UY:U]=[Y:C]$. This proves irreducibility.
The product is generically reduced in characteristic zero and
finite flat over $X$, so it is reduced as well.

\smallskip
\noindent\emph{The unramified quotient.}
The distinction between a common subfield and an abstract
common quotient can be made explicit. The preceding proof only
needed the abelian $2$-group bound. In fact the largest quotient
$Q$ of $H$ unramified over $U$ is cyclic of order four.
The kernel of $H\to\operatorname{Gal}(X_1(91)/U)$ is generated by
the upper unipotent groups and the auxiliary factor, all killed by
the inertia calculation above. Thus for every unramified intermediate
cover $E\to U$ we have
\[
 X\longrightarrow X_1(91)\longrightarrow E\longrightarrow U.
\]
Conversely, every unramified intermediate cover of $X_1(91)\to U$
is intermediate in $X\to U$. Hence $Q$ is dual over $\C$ to the
Shimura subgroup of $J_0(91)$
\cite[Theorem~1 and Corollaries~1--2]{LO}. Our upper left entry
is the inverse of the lower right entry used there modulo $91$.

We compute $Q$ explicitly to identify the quadratic subcover.
Divide $H$ by the normal subgroup generated by all inertia groups. The calculation above kills both order-three subgroups
in $\F_7^\times\times\F_{13}^\times$ and we must also divide by
the simultaneous sign. Thus $|Q|\le6\cdot12/(3^2\cdot2)=4$.
Conversely, for the upper left entries $a,b$ of the two triangular
matrices define
\[
 \chi(a,b)=\left(\frac a7\right)b^3\in\F_{13}^{\times},
\]
viewing the Legendre symbol as a sign in $\F_{13}^\times$.
Both factors change sign under simultaneous negation. This gives
a character of $H$ with image the subgroup of order four, since
$b$ runs through $\F_{13}^\times$ even with $a=1$. Every inertia
group has odd order, so the character factors through $Q$.
Consequently $\chi^2(a,b)=b^6$ cuts out the unique quadratic
subextension of $X/U$ unramified everywhere. This distinguishes
it from $UV/U$ even when $m$ and $n$ share prime factors.

\section*{Proof checks and research process}
The \href{https://github.com/Tom-MengTong/lean-math-papers/tree/85b69b3e8b9748ad37c08efb5e5cfa7cb6c01707/papers/quaternionic-correspondences}{Lean~4 companion and build instructions}
are in \texttt{Tom-MengTong/lean-math-papers}, commit \texttt{85b69b3e}.
The Lean proofs are conditional. From the data in
\texttt{KR.Paper.Input}, the theorem \texttt{KR.Paper.one\_way}
deduces orbit finiteness at small degree, compares multiplicities
and lifts unramified maps to prove the degree bound.
Starting with an overgroup of a principal subgroup, the code
selects local bases on the Bruhat--Tits tree, constructs a maximal
order and bounds the index at the least level.
Given the arithmetic inputs in \texttt{KR.Orders.Source} and the
geometric data for graphs at the least odd prime outside the support,
\texttt{KR.Orders.Source.automorphisms} identifies the normalizer
quotient with the automorphism group. Lean also checks the eight
genus thresholds and the prime tails. A finite model counts endpoints
after removing the dual branch at each first step.

The modular interpretation, local order descriptions, strong
approximation, volume formula, moduli spaces, Tate-module comparison,
spectral and specialization results and local analytic branches
remain on paper. For Section~\ref{sec:linear} a separate Lean
calculation checks the quotient of diagonal exponents.
Given a unital ring homomorphism from a division ring to $M_2(\R)$, Lean
also proves that no image element whose determinant has square
one anticommutes with the standard complex structure. Only the
multiplier must lie in the image.
The paper treats moduli, inertia and the field intersection.
No proof relies on numerical experiments.

The companion uses mathlib and adapts the
\href{https://github.com/chrisflav/bruhat-tits/tree/1d61dd553feb2d1ed35c249298304b818765779c}{Bruhat--Tits tree formalization}
of Judith Ludwig and Christian Merten (commit \texttt{1d61dd55}).
We use their tree and the action on lattice classes.

OpenAI Codex, Anthropic Claude and other AI systems contributed to
the mathematics, literature searches, drafting, checks and formalization.
AI reviews suggested the second split count and the common Hecke
neighbour in the quadratic comparison (see Sections~\ref{sec:gonality}
and~\ref{sec:quadratic} for antecedents), as well as the second proof of
$V(\R)=\varnothing$ and the cyclic quotient calculation in
Section~\ref{sec:linear}.

\end{document}